\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\C}{\mathbb C}
\title{Harmonic-overlap minimax estimation with a finite quantum phase reference}
\author{Lin Tao}
\date{}
\hypersetup{pdftitle={Harmonic-overlap minimax estimation with a finite quantum phase reference},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
We study estimation of a known Hermitian contraction on an unknown pure $d$-level system, when each supplied copy is jointly phase-twirled with a fresh known finite pure clock and all total-charge sectors are retained. Write $p_n$ for the clock populations and $h_*=\min_{1\le r<d}\sum_n2p_np_{n+r}/(p_n+p_{n+r})$. For every clock and every copy count $M$, the worst-observable minimax mean squared error is $\Theta_d(\min\{1,(Mh_*)^{-1}\})$ when $h_*>0$, and equals one exactly when $h_*=0$. The upper bound is a blockwise unbiased observable with second moment of order $h_*^{-1}$, rather than squared inverse visibility. The matching lower bound uses exact rank-one block fidelities and holds against arbitrary collective measurements. The constants are uniform in the clock size and through arbitrarily small nonzero overlaps.
\end{abstract}

\section{Experiment and risk}
A finite quantum reference can restore relative phase information even when no absolute phase is available. The $U(1)$ twirl and relational charge sectors are standard in treatments of superselection rules \cite[Secs.~II.B and IV.A]{review}. The bounded uniform phase token of Bartlett, Rudolph, Spekkens and Turner \cite[Sec.~IV]{token} gives a qubit with coherent interior charge sectors and incoherent endpoints. We keep the full charge-resolved state, allow an arbitrary known pure token, and ask for uniform finite-copy estimation rather than a communication fidelity or a specified recovery map.

Let $d\ge2$ and $N\ge0$ be finite integers. The system and clock charges are
\[
 H_S=\operatorname{diag}(0,\ldots,d-1),\qquad
 H_C=\operatorname{diag}(0,\ldots,N).
\]
Write the known unit clock $\ket c=\sum_{n=0}^N c_n\ket n$, set $p_n=|c_n|^2$, and extend both sequences by zero. The supplied record of one input density matrix $\rho$ is the state
\begin{equation}
 \mathcal E_c(\rho)=\int_0^{2\pi}U_\varphi
 (\rho\otimes\ket c\bra c)U_\varphi^*
 \frac{d\varphi}{2\pi},\qquad
 U_\varphi=e^{-\ii\varphi(H_S+H_C)}.                 \label{eq:twirl}
\end{equation}
The experiment supplies $M\ge1$ independent copies of this record, with fresh clocks and independent twirls. It does not supply the unknown phase, a common global-only twirl of all pairs, a coherent preparation oracle, or reused clock resources. All orthogonal total-charge blocks remain available. Any collective POVM, including adaptive or randomized measurements of the supplied state, is allowed.

For a known $O=O^*$ with $\|O\|\le1$ the target on the unknown unit ray $\psi\in\C^d$ is $\mu_O(\psi)=\langle\psi,O\psi\rangle$. Define
\begin{align}
 R_M(c,O)&=\inf_{\widehat\mu}\sup_{\|\psi\|=1}
 \mathbb E_\psi(\widehat\mu-\mu_O(\psi))^2,\nonumber\\
 R_M^*(c)&=\sup_{O=O^*,\,\|O\|\le1}R_M(c,O).
                                                        \label{eq:risk}
\end{align}
Here $\widehat\mu$ ranges over estimators using the stated measurements and may depend on $c,d,M,O$ but not on $\psi$. Define the charge-pair harmonic overlaps
\begin{equation}
 h_r=\sum_{n\in\mathbb Z}\frac{2p_np_{n+r}}{p_n+p_{n+r}},
 \qquad h_*=\min_{1\le r<d}h_r,                          \label{eq:overlap}
\end{equation}
where $0/0=0$. The sums are finite, and $0\le h_r\le1$ follows from $2ab/(a+b)\le(a+b)/2$.

\begin{theorem}\label{thm:main}
For all $d,N,M$ and known complex unit clocks as above, if $h_*>0$ then
\begin{equation}
 \frac1{32}\min\left\{1,\frac1{Mh_*}\right\}
 \ \le R_M^*(c)\ \le\
 2d\min\left\{1,\frac1{Mh_*}\right\}.                    \label{eq:main}
\end{equation}
If $h_*=0$, then $R_M^*(c)=1$ for every $M$. The upper bound holds even for mixed inputs. The lower bound concerns the worst contraction, not every given $O$.
\end{theorem}

The key distinction from an effective visibility model is that rare, informative total-charge sectors are not averaged away. Their contribution enters the second moment linearly. This gives the same harmonic overlap in both bounds without assuming any clock population bounded away from zero.

\section{Charge-resolved inverse observable}
The total charge $k$ is in $\{0,\ldots,N+d-1\}$. Identify the sector basis vectors $\ket{i,k-i}$ with coordinate $i$, retaining only indices with $0\le k-i\le N$. Equivalently pad by zero to $d$ coordinates and let
\[
 C_k=\operatorname{diag}_{0\le i<d}(c_{k-i}).
\]
The phase integral in \eqref{eq:twirl} removes matrix elements connecting different total charges, and hence
\begin{equation}
 \mathcal E_c(\rho)=\bigoplus_k C_k\rho C_k^*,
 \qquad\sum_k C_k^* C_k=I.                                \label{eq:blocks}
\end{equation}
This is an identification of the physical charge sectors with their coordinate spaces, not an assumption of extra zero-sector degrees of freedom. A blockwise measurement is charge preserving. Dephasing a collective POVM in the charge flags of every copy also leaves its outcome probabilities unchanged on the given records.

Assume $h_*>0$. Put $a_{ki}=p_{k-i}$. Define $A=\bigoplus_k A_k$ from the known $O$ by
\begin{equation}
 (A_k)_{ii}=O_{ii},\qquad
 (A_k)_{ij}=
 \frac{2c_{k-i}\overline{c_{k-j}}}
 {h_{|i-j|}(a_{ki}+a_{kj})}\,O_{ij}\quad (i\ne j).
                                                            \label{eq:lift}
\end{equation}
Set a zero-denominator entry to zero and compress to the physical sector. The multiplier is conjugate symmetric, making $A$ Hermitian. The clock phase enters with the displayed orientation: multiplication by $\overline{c_{k-i}}$ on the left and $c_{k-j}$ on the right yields $2a_{ki}a_{kj}$. Summing over $k$ gives
\begin{equation}
 \sum_k C_k^*A_k C_k=O.                                    \label{eq:adjoint}
\end{equation}
Consequently the outcome of a spectral measurement of $A$ has exactly the desired mean for any input density. The eigenvalues of $A$ are not required to lie in $[-1,1]$.

The variance requires a second-moment estimate, not a norm estimate on $A$. Write $w_{kij}$ for the multiplier in \eqref{eq:lift}, with $w_{kii}=1$. For a system vector $v$, apply Cauchy--Schwarz to each row of $A_k C_k v$:
\begin{equation}
 \sum_k\|A_k C_k v\|^2
 \le d\sum_j |v_j|^2\sum_i |O_{ij}|^2 S_{ij},
 \quad S_{ij}=\sum_k |w_{kij}|^2 a_{kj}.                  \label{eq:cs}
\end{equation}
The diagonal is $S_{jj}=1$. For $r=|i-j|>0$,
\begin{align}
 S_{ij}
 &=\frac4{h_r^2}\sum_k
 \frac{a_{ki}a_{kj}^2}{(a_{ki}+a_{kj})^2}\nonumber\\
 &\le\frac4{h_r^2}\sum_k
 \frac{a_{ki}a_{kj}}{a_{ki}+a_{kj}}=\frac2{h_r}.
\end{align}
All omitted physical coordinates in \eqref{eq:cs} only decrease its right side. Since $O$ is a contraction, each column satisfies $\sum_i |O_{ij}|^2\le1$. Thus
\begin{equation}
 \sum_k C_k^*A_k^2C_k\preceq\frac{2d}{h_*}I.              \label{eq:moment}
\end{equation}
By positivity and linearity this bounds the second moment uniformly for every input density, with no assumption about the smallest nonzero $p_n$. Measure $A$ on every supplied copy and take the sample mean, clipped to $[-1,1]$. Its squared risk is at most $2d/(Mh_*)$. The zero estimator has risk at most one; choose the better bound in advance. This proves the asserted upper bound. For diagonal $O$, a direct system charge measurement has variance at most one even at $h_*=0$.

\section{Collective lower bound and exact aliasing}
Choose a charge difference $r$ attaining $h_*$, and use the pair of pure system states
\[
 \psi_\pm=(\ket0+e^{\pm\ii\theta}\ket r)/\sqrt2.
\]
For $Y=-\ii\ket0\bra r+\ii\ket r\bra0$ (zero on the complement) the targets are $\pm\sin\theta$. This is a fixed contraction for the known clock. Put $t=\sin^2\theta$. In charge block $k$ the two unnormalized pure vectors are
\[
 u_{k,\pm}=\big(c_k\ket{0,k}
       +e^{\pm\ii\theta}c_{k-r}\ket{r,k-r}\big)/\sqrt2 .
\]
Missing basis vectors have zero coefficients. The common block weight is $(a+b)/2$, with $a=p_k,\ b=p_{k-r}$. Root fidelity means $F(\omega,\omega')=\|\sqrt\omega\sqrt{\omega'}\|_1$. Orthogonal direct sums give a sum of block fidelities, and a rank-one unnormalized pair gives the modulus of the inner product. Calculation of $|a+b e^{-2\ii\theta}|^2$ then yields the exact identity
\begin{equation}
 F=\sum_k \frac{a+b}{2}\sqrt{1-\frac{4ab}{(a+b)^2}t}.
                                                        \label{eq:fidelity}
\end{equation}
Zero-weight blocks contribute zero. In \eqref{eq:fidelity} the clock weights are inside the square-root sum; none has been discarded.

For $0\le x\le1$ we have $1-x\le\sqrt{1-x}\le1-x/2$, whence
\begin{equation}
 \frac{h_r t}{2}\le1-F\le h_r t.                         \label{eq:fidelitybound}
\end{equation}
Put $\omega_\pm=\mathcal E_c(\psi_\pm\psi_\pm^*)$. Root fidelity is multiplicative on tensor products by multiplicativity of singular values. The trace distance of the two $M$-copy states, $D_M=\tfrac12\|\omega_+^{\otimes M}-\omega_-^{\otimes M}\|_1$, obeys the fidelity--trace distance inequality \cite[Theorem~1, Eq.~(46)]{fv}
\[
 D_M^2\le1-F^{2M}\le2M(1-F)\le2Mh_r t .
\]
Equivalently the first inequality follows here by purifying the two direct sums using a common orthogonal block register and choosing each relative block phase so that overlaps add as absolute values, then contracting pure-state trace distance under partial trace. This also handles zeros directly.

Take $t=\min\{1,(8Mh_r)^{-1}\}$ when $h_r>0$, so $D_M\le1/2$. For any collective measurement and estimator, its sign is a binary test between the two states. The equal-prior error probability is at least $(1-D_M)/2$: every effect $0\preceq E\preceq I$ obeys $|\tr E(\omega_+^{\otimes M}-\omega_-^{\otimes M})|\le D_M$. Wrong sign costs at least $t$ in squared error (ties can be resolved arbitrarily). Hence the worst risk is at least
\[
 \frac{t}{2}(1-D_M)\ge \frac{t}{4}
 \ge\frac1{32}\min\{1,(Mh_*)^{-1}\}.
\]
This is a finite-copy result for arbitrary collective measurements. It does not assume unbiasedness, asymptotic normality, or inference based only on a phase Fisher information.

If instead $h_*=0$, choose $r$ with $h_r=0$. In every block at most one of $p_k,p_{k-r}$ is nonzero. The orthogonal inputs $(\ket0\pm\ket r)/\sqrt2$ then give exactly the same block density and the same weight in every block, hence identical full records for every number of copies. Their expectation of $X=\ket0\bra r+\ket r\bra0$ is $\pm1$. Any estimator $T$ has the same law on both hypotheses, so the mean of the two squared risks is $1+\mathbb E[T^2]\ge1$. The zero estimator attains one. This proves the remaining assertion of Theorem~\ref{thm:main}.

\section{Visibility, examples and scope}
If $p_n=1/(N+1)$ on $\{0,\ldots,N\}$, then $h_r=(N+1-r)_+/(N+1)$. In particular for $d=2$, $h_1=N/(N+1)$, exactly the intact conditional-recovery probability for the uniform token in \cite[Eqs.~(56)--(59)]{token}. If $N<d-1$, some needed difference is absent and $h_*=0$.

Uniform phase-aligned visibility does not generally measure the available information. For $d=2$ and a nonnegative-amplitude clock with
\[
 p=(1-\epsilon,\,0,\,\epsilon/2,\,\epsilon/2),
 \qquad 0<\epsilon<1,
\]
we have $h_1=\epsilon/2$ but scalar overlap $v_1=\sum_n\sqrt{p_np_{n+1}}=\epsilon/2$. Thus $h_1/v_1^2=2/\epsilon$ can grow without bound. Retaining total-charge flags permits an estimator with only linear inverse overlap cost. Indeed taking only a dephased qubit with coherence multiplier $v_1$ would give the balanced-phase fidelity loss of order $v_1^2 t$ instead of \eqref{eq:fidelitybound}. This is a different observation experiment. Also the known clock $c=(1,1,-1)/\sqrt3$ has $h_1=2/3$ while the uncorrected complex overlap $\sum_n c_{n+1}\overline{c_n}$ vanishes. The explicit phase weights in \eqref{eq:lift} avoid that cancellation.

For comparison, the balanced two-charge phase family $(\ket0+e^{\ii\vartheta}\ket r)/\sqrt2$ has parameter-independent block probabilities. Conditioned on a nonzero block, the state is pure with phase information $4ab/(a+b)^2$ (four times the variance of the projector on the second component). Weighting by $(a+b)/2$ gives the local quantum Fisher information $h_r$. The full finite lower bound is stronger than this local calculation alone. For $a,b\ge0$, $\min(a,b)\le2ab/(a+b)\le2\min(a,b)$, so $h_r$ also measures a genuine common-population cost; it need not track the clock variance.

The reference-frame formalism of \cite{review,token} establishes the charge-sector description, not the uniform estimation theorem here. Our claims depend on exact fresh, independently twirled pairs, known pure clock coefficients, fixed finite system dimension and full block access. They do not cover an unknown or mixed clock, a single global twirl with intercopy phase resources, reused clocks, physical implementation of charged gates, gravity, or optimization over clock preparations. No exact minimax constant is claimed for the general $d$-dimensional case. The examples and finite computation in the accompanying checker test the algebra; the proof is independent of them.

\paragraph{Acknowledgment of AI assistance.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.


\begin{thebibliography}{9}
\bibitem{review} S.~D. Bartlett, T.~Rudolph and R.~W. Spekkens, Reference frames, superselection rules, and quantum information, \emph{Rev. Mod. Phys.} \textbf{79}, 555 (2007), \href{https://arxiv.org/abs/quant-ph/0610030}{arXiv:quant-ph/0610030v3}.
\bibitem{token} S.~D. Bartlett, T.~Rudolph, R.~W. Spekkens and P.~S. Turner, Quantum communication using a bounded-size quantum reference frame, \emph{New J. Phys.} \textbf{11}, 063013 (2009), \href{https://arxiv.org/abs/0812.5040}{arXiv:0812.5040v2}.
\bibitem{fv} C.~A. Fuchs and J. van de Graaf, Cryptographic distinguishability measures for quantum-mechanical states, \emph{IEEE Trans. Inf. Theory} \textbf{45}, 1216--1227 (1999), \href{https://arxiv.org/abs/quant-ph/9712042}{arXiv:quant-ph/9712042v2}.
\end{thebibliography}
\end{document}